\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,hmargin=1.04in,top=1.0in,bottom=1.02in,headheight=22pt,headsep=21pt,footskip=31pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,microtype,booktabs,xcolor,fancyhdr}
\definecolor{ink}{HTML}{122C41}
\definecolor{accent}{HTML}{006B66}
\definecolor{rulegray}{HTML}{B9CFD0}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={Covering thirteen points by disjoint open unit discs},
  pdfsubject={Discrete geometry},pdfauthor={}]{hyperref}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulegray}\leaders\hrule height .5pt\hfill}}
\newcommand{\head}[1]{\par\addvspace{9pt}{\color{accent}\sffamily\bfseries\large #1\par}\nobreak}
\newcommand{\sect}[2]{\par\addvspace{10pt}\refstepcounter{section}\label{#1}%
  \pdfbookmark[1]{\thesection. #2}{#1-bm}%
  {\color{ink}\sffamily\bfseries\Large \thesection.\ #2\par}\nobreak}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\la}{\Lambda}
\newcommand{\dd}{\,d}
\newcommand{\av}{\overline F}
\newcommand{\unit}{u_\theta}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\sinc}{sinc}
\begin{document}
\pdfbookmark[0]{Covering thirteen points by disjoint open unit discs}{paper}
{\color{ink}\sffamily\bfseries\fontsize{24.88}{28}\selectfont
Covering thirteen points by disjoint\\[2pt] open unit discs\par}
\vspace{5pt}

\textbf{Abstract.}
We give a computer-assisted proof that any thirteen points in the plane can be covered by pairwise disjoint open unit discs. One rigid motion of the triangular lattice packing suffices. We adapt Perrault's argument for twelve points by combining the shortfall and excess for each pair before bounding the average over rotations. An integer calculation bounds the resulting circular average for pair distances up to $64$. A Fourier estimate covers all larger distances.

\head{The covering problem}
How many points can we always cover, regardless of their positions? Naoki Inaba \cite{inaba} showed by averaging over translations that any ten points can be covered. Translate the triangular lattice of spacing $2$ uniformly over a fundamental cell. Each point misses the open unit discs with probability $1-\pi/(2\sqrt3)$. For ten points the expected number missed is less than one, so some translation covers all ten. For eleven points the expectation already exceeds one.

\textbf{Theorem.}
Let $\la=\Z(2,0)+\Z(1,\sqrt3)$. For every set of thirteen points in $\R^2$, some rotation and translation of $\la$ places each point at distance \emph{strictly less than} $1$ from a lattice site.

The open unit discs about the occupied sites are pairwise disjoint since distinct sites are at least $2$ apart. Keeping only these discs gives a finite cover. Let $\sigma$ be the largest number of points we can always cover by pairwise disjoint open unit discs, as in Bundo and Nakai \cite{bn}. Together with their example of $43$ points that cannot be covered \cite[Theorem~1]{bn}, the theorem gives $13\le\sigma\le42$.

\head{From twelve points to thirteen}
Aloupis, Hearn, Iwasawa and Uehara \cite[\S\S3, 5]{ahiu} studied the translations that miss a point and suggested allowing rotations. Bundo and Nakai \cite[\S4.1, eq.~(8)]{bn} identified a numerical error in the argument for twelve points and showed that the argument gives eleven. They proved the twelve-point result for open discs by translations alone, using weights adapted to a closest pair \cite[Theorem~3]{bn}.

Perrault \cite[Theorem~1.1]{perrault} proved a twelve-point theorem for closed discs with disjoint interiors by averaging over rotations. He explains in \cite[\S10]{perrault} why his estimate for distant pairs falls short for thirteen points. We use his loss identity, directional comparison and graph argument. We raise the cap in the comparison from $0.0162$ to $0.025$ and subtract one twelfth of each pair's excess from the shortfall before estimating the circular average.

A counterexample would force the mean of the circular averages over the $78$ pairs to exceed $0.00472$. Only pairs at distances in $[1.9,2.1]$ can have a circular average that large. At most $56$ pairs have such distances, which leads to a contradiction.

\textbf{Verification.} Section~\ref{arithmetic} explains how to reproduce the bounds using the Python script included with the source of this paper.

\newpage
\sect{holes}{What a counterexample would force}
We first describe the translations that miss at least one point, following Elser \cite[\S2]{elser}, Aloupis et al.\ \cite[Observation~1]{ahiu} and Perrault \cite[\S2]{perrault}. We may assume the thirteen points are distinct. If any points coincide, retain each distinct point and add new points until there are thirteen.

Rotate the points by an angle $\alpha$ and denote the rotated points by $p_1,\ldots,p_{13}$. Rotating the points is equivalent to rotating the packing in the opposite direction. A translation $x$ of $\la$ is determined modulo $\la$, so we work on the torus $\R^2/\la$ of area $2\sqrt3$ with distance
\[
 d(x,p_i)=\min_{c\in p_i+\la}|x-c|.
\]
The open discs centered at $x+\la$ miss $p_i$ exactly when $d(x,p_i)\ge1$. Call this closed set of translations the \emph{hole} of $p_i$. The open unit disc about $p_i$ projects injectively to the torus, so each hole has area $H=2\sqrt3-\pi$.

Suppose that every translation fails at every rotation. Then for each $\alpha$ the holes cover the torus. In one turn only finitely many angles make two points coincide modulo $\la$, since the circle traced by a nonzero difference vector meets $\la$ in finitely many points. Fix any other angle.

Assign each translation $x$ to a point $p_i$ maximizing $d(x,p_i)$ among the thirteen points. Ties have area zero. In a bounded fundamental cell only finitely many lattice copies can realize these distances, so ties lie on finitely many perpendicular bisectors. Every assigned region lies in the corresponding hole, since $\max_i d(x,p_i)\ge1$. Let the \emph{loss} $L_i$ be the area of the hole of $p_i$ assigned to other points. The regions of areas $H-L_i$ partition the torus, giving Perrault's loss identity \cite[Proposition~3.2]{perrault} in the form
\begin{equation}\label{loss}
 \sum_{i=1}^{13} L_i=13H-2\sqrt3.
\end{equation}

\sect{rays}{Measuring the loss along a ray}
Use the Voronoi hexagon of $p_i+\la$ centered at $p_i$ as a fundamental cell, and take $p_i$ as origin. Write $\unit=(\cos\theta,\sin\theta)$ and let $\phi$ be the distance from $\theta$ to the nearest multiple of $\pi/3$. The six sides have distance $1$ from the origin, so the ray ends at radius $h=\sec\phi$. The hole has area per unit angle $q=(h^2-1)/2=\tfrac12\tan^2\phi$.

For a displacement $v=p_j-p_i$, $j\ne i$, define the maximum projection
\[
 m_v(\theta)=\max_{c\in v+\la}\frac{2\unit\cdot c}{|c|^2}.
\]
Some copy has positive projection, and the projections tend to zero as $|c|\to\infty$, so the maximum is positive and attained. For $1\le s\le h$, the distance to $p_i$ is $s$. Point $p_j$ is at least as far away precisely when
\[
 |s\unit-c|\ge s\quad\text{for all }c\in v+\la
 \quad\Longleftrightarrow\quad s\,m_v(\theta)\le1.
\]
Thus every nonempty interval lost to another point starts at radius $1$, up to ties.

\newpage
\head{Which displacements contribute to the loss?}
Since these intervals are nested, the area of their union per unit angle is the largest of the individual areas. With $t_+=\max(t,0)$, Perrault's polar formula \cite[Proposition~3.3]{perrault} becomes
\[
 \ell_v(\theta)=\min\!\left(q,\frac{(m_v(\theta)^{-2}-1)_+}{2}\right),
 \qquad L_i=\int_0^{2\pi}\max_{j\ne i}\ell_{p_j-p_i}(\theta)\dd\theta.
\]

For fixed $i$ and $\theta$, call a displacement $v=p_j-p_i$ \emph{active} if $m_v(\theta)\le1$. At least one displacement is active in every direction. Indeed, at radii $s<1$ the hole of $p_i$ is absent. The finite union of the other holes is closed and contains the points $s\unit$ as $s\uparrow1$, hence contains $\unit$. At radius $1$ some $p_j$ is therefore at distance at least $1$. This limit argument adapts \cite[Lemma~3.4]{perrault} to open discs. Equality matters here, even though an active displacement with $m_v=1$ has zero loss.

\sect{pairs}{A signed inequality for every pair}
We compare the loss density with the capped density $w=\min(q,1/40)$. For an active displacement we count the full shortfall $(w-\ell_v)_+$ and subtract one twelfth of the excess $(\ell_v-w)_+$. This amounts to averaging the analogue of Perrault's bound \cite[Proposition~4.1]{perrault} over the twelve choices of the other point, with the cap raised from $0.0162$ to $0.025$.

Put $b(z)=\max(z,z/12)$. Define the signed integral $F$ and its circular average $\av$ by
\begin{equation}\label{signed}
 F(v)=\int_0^{2\pi}\mathbf{1}_{\{m_v\le1\}}\,b(w-\ell_v)\dd\theta,
 \qquad \av(r)=\frac1{2\pi}\int_0^{2\pi}F(r u_\alpha)\dd\alpha.
\end{equation}
Set $F=0$ on $\la$, which does not affect the averages for $r>0$. The integrands are bounded and measurable since $m_v$ off $\la$ is a countable supremum of continuous functions. For $v\notin\la$, we have $F(v)=K(v)-E(v)/12$ in the notation of \cite[\S4.2]{perrault} with the new cap and activity convention. Indeed, an inactive displacement has $\ell_v=0$ and hence no excess.

For each $i$ and $\theta$ we have
\[
 w-\max_{j\ne i}\ell_{p_j-p_i}\ \le\!
 \sum_{\substack{j\ne i\\ m_{p_j-p_i}\le1}} b(w-\ell_{p_j-p_i}).
\]
If the left side is positive, each active term is at least that large and there is at least one. Otherwise each term is at least one twelfth of the left side and there are at most twelve.

To integrate the left side, split each of the twelve sectors at $\phi=\arctan a$, where $a=1/\sqrt{20}$ and $q=1/40$. The total capped area is
\[
 P=\int_0^{2\pi}w\dd\theta
 =6(a-\arctan a)+\tfrac3{10}(\pi/6-\arctan a).
\]
In particular $0.11279<P<0.11280$. These bounds follow by bracketing $\arctan a$ with the alternating sums through degrees $13$ and $15$ and bounding $a$ by squaring.

\newpage
\head{Averaging over rotations}
Integrate the pair inequality over $\theta$ and sum over $i$. Since $F(-v)=F(v)$ by shifting $\theta$ by $\pi$, we obtain
\[
 13P-\sum_{i=1}^{13}L_i\le 2\sum_{i<j} F(p_j-p_i).
\]
For each pair, $p_j-p_i$ traces a circle of radius $r_{ij}=|p_j-p_i|$ as $\alpha$ varies. Average over $\alpha$ as in \cite[Proposition~5.1]{perrault}. The exceptional angles have measure zero, so \eqref{loss} gives
\begin{equation}\label{needed}
 \frac1{78}\sum_{i<j}\av(r_{ij})
 \ \ge\ \frac{P-H+2\sqrt3/13}{12}>0.00472.
\end{equation}

\sect{contradiction}{The contradiction}
The estimates we will prove in Sections~\ref{near}--\ref{tail} are
\begin{equation}\label{targets}
 \av(r)\le
 \begin{cases}
 0.00522 & \text{if }1.9\le r\le2.1,\\
 0.00320 & \text{otherwise}.
 \end{cases}
\end{equation}
The larger bound exceeds the lower bound in \eqref{needed}. We use Perrault's four-point and graph argument \cite[Lemmas~5.2--5.3]{perrault} to limit how often the larger bound is needed.

Join two points when their distance lies in $[1.9,2.1]$. Any four distinct planar points determine an angle of at least $90^\circ$. If the points form a convex quadrilateral, take a largest interior angle. If one point lies inside the triangle of the others, the three angles about that point sum to $360^\circ$. Three collinear points give a straight angle. If all six pairs were joined, the opposite side would have length at least $1.9\sqrt2>2.1$. Thus the graph contains no four-clique.

Tur\'an's theorem gives at most $\lfloor13^2/3\rfloor=56$ edges. To see the bound directly, in a remaining graph on $m$ vertices take a largest clique of size $s\le3$. Each vertex of the graph has at most $s-1$ neighbors in the clique, so the sum of the degrees of clique vertices is at most $m(s-1)$. Delete a clique vertex of degree at most $\lfloor2m/3\rfloor$ and repeat. This counts each edge once and gives $\sum_{m=1}^{13}\lfloor2m/3\rfloor=56$ as an upper bound.

Consequently \eqref{targets} would imply
\[
 \frac1{78}\sum_{i<j}\av(r_{ij})
 \le \frac{56(0.00522)+22(0.00320)}{78}<0.004651,
\]
contradicting \eqref{needed}.

\head{How we bound the circular averages}
We first control $F$ close to lattice sites, where the formula for $m_v$ becomes singular. We then bound $F$ on overlapping balls that cover the torus. These bounds enclose entire circular sectors for $r\le64$. For $r\ge64$ we use the same bounds to construct a periodic majorant whose Fourier series we can average term by term.

\newpage
\sect{near}{Near a lattice point}
The signed integral $F$ is $\la$-periodic and invariant under rotations by $\pi/3$ and reflection in the horizontal axis. These symmetries follow from \eqref{signed} by changing the angular variable. We claim that $F(v)\le0.0022$ when $0<|v|\le0.008$. Periodicity gives the same bound near every lattice site.

On the half-circle $\unit\cdot v\le0$, the central copy $v$ has nonpositive projection. For $c\in\la\setminus\{0\}$, inversion gives
\[
 \left|\frac{2(c+v)}{|c+v|^2}-\frac{2c}{|c|^2}\right|
 =\frac{2|v|}{|c|\,|c+v|}\le\frac{0.008}{2-0.008}.
\]
The largest unperturbed projection is $1/h=\cos\phi$ by the Voronoi inequalities. If $m_v\le\cos\phi$, then $\ell_v=q$. Otherwise, the derivative of $(t^{-2}-1)/2$ has absolute value at most $(2/\sqrt3)^3$ for $t\ge\cos\phi\ge\sqrt3/2$. Thus in either case
\[
 \ell_v\ge q-(2/\sqrt3)^3\,\frac{0.008}{1.992}\ge q-0.0064.
\]
The integrand in \eqref{signed} is therefore at most $b(0.0064-(q-w))$. This also holds when $v$ is inactive, since then $\ell_v=0$ and $q\le0.0064$.

Write $b(z)=z/12+11z_+/12$. The positive part above is at most $0.0064$ and vanishes unless $q\le0.0314$, hence $\phi\le\tan\phi\le\sqrt{0.0628}<0.251$. Such directions have length at most $6(0.251)=1.506$ on any half-circle. Also, $\int(q-w)\dd\theta=(H-P)/2$ on a half-circle by periodicity.

On the other half-circle activity requires $0<\unit\cdot v\le |v|^2/2$ by considering the central copy. The angular length is at most $2\arcsin(0.004)<0.009$. Since $w\le0.025$, adding both contributions gives
\begin{equation}\label{nearbound}
 F(v)\le \frac{0.0064\pi-(H-P)/2}{12}
 +\frac{11}{12}(0.0064)(1.506)+(0.009)(0.025)<0.0022.
\end{equation}

\sect{balls}{A mesh of upper bounds on whole balls}
Use the basis $(2,0),(1,\sqrt3)$ and reduce both lattice coordinates modulo one. For $N=4096$, each entry $G_{ij}$ of the fine mesh will bound $F$ throughout the closed Euclidean ball of radius $\delta=7/12500=0.00056$ about the site $(i/N,j/N)$ in these coordinates.

Compute the entries with $0\le j\le i$, $2i+j\le N$. The rotation $(i,j)\mapsto(-j,i+j)$ and the reflection $(i,j)\mapsto(j,i)$ fill the mesh. The verifier checks that no site is left empty. A representative center
\[
 z=(x,y)=\big((2i+j)/N,\sqrt3\,j/N\big)
\]
lies in the sector $0\le y\le x/\sqrt3$, $0\le x\le1$. In this sector the boundary of the Voronoi hexagon is $x=1$, so $z$ belongs to the hexagon and $|z|\le|c|$ for every $c\in z+\la$. If $|z|<0.0074$, use \eqref{nearbound} since $|z|+\delta<0.008$.

\newpage
\head{Which lattice copies are needed?}
For $|z|\ge0.0074$, retain the copies $c\in z+\la$ with $|c|^2\le5.35$. Write $c=(x+2i+j,y+\sqrt3\,j)$ with new integer indices $i,j$. It suffices to search $-2\le i,j\le2$. Indeed, $|y+\sqrt3\,j|$ excludes $|j|\ge2$, and for $|j|\le1$, $|x+2i+j|$ excludes $|i|\ge3$.

Throughout the ball, omitted copies have projection less than
\[
 2/(\sqrt{5.35}-\delta)<\sqrt3/2\le\cos\phi.
\]
They cannot cause inactivity. Even if an omitted copy maximizes the projection, the clipped loss then equals $q$. In particular, ignoring these copies does not change the integrand.

\head{Projecting the balls onto a ray}
Since $|c|\ge |z|>\delta$, inversion $c\mapsto2c/|c|^2$ maps the ball about $c$ to a ball with center $A_c$ and radius $s_c$ given by
\[
 A_c=\frac{2c}{|c|^2-\delta^2},\qquad
 s_c=\frac{2\delta}{|c|^2-\delta^2}.
\]
Indeed, a vector $a\ne0$ belongs to the image precisely when
\[
 \left|\frac{2a}{|a|^2}-c\right|^2\le\delta^2
 \quad\Longleftrightarrow\quad
 (|c|^2-\delta^2)|a|^2-4a\cdot c+4\le0.
\]
Completing the square gives the stated ball. For an angular bin with midpoint $t$ and half-width $\eta$, the projections therefore lie in
\[
 A_c\cdot u_t\ \pm\big(s_c+\eta\,\norm{A_c}_1\big),
\]
since $|u_\theta-u_t|\le|\theta-t|$. Section~\ref{arithmetic} accounts for rounding these endpoints.

\head{A signed upper bound on a bin}
Use $M=24576$ equal bins starting at $-\pi$. In each bin maximize the lower and upper projection endpoints separately over the retained copies. If the lower maximum exceeds $1$, the integrand vanishes throughout the bin. Otherwise round the upper maximum up to a multiple of $10^{-6}$ and clip to $[0.85,1]$, obtaining $m^+$.

Let $q^-$ bound $q$ from below and $w^+$ bound $w$ from above on this bin. The bin endpoints suffice because $M$ is divisible by twelve, so every extremum of the folded angle is a bin endpoint. We use the upper bound
\begin{equation}\label{bin}
 b\!\left(w^+ -\min\left(q^-,\tfrac12((m^+)^{-2}-1)\right)\right).
\end{equation}
For active displacements, $m^+$ bounds the retained maximum from above. Since $(t^{-2}-1)/2$ decreases on $(0,1]$, the subtracted term bounds the loss from below. If inactivity is possible, $m^+=1$ and \eqref{bin} is nonnegative, as required to bound the zero integrand. Rounding the subtracted term down preserves the upper bound.

Multiply the sum of the signed bin bounds by $2\pi/M$, rounding upward as in Section~\ref{arithmetic}. This gives a single upper bound $G_{ij}$ valid on the entire ball.

\newpage
\sect{radii}{Checking all radii through 64}
To bound $\av(r)$ for every $r\le64$, we divide the radii into intervals and use one mesh entry for each angular sector of an interval. For $3.6\le r\le64$ we use a coarser mesh so that fewer sectors suffice.

\head{The coarse mesh}
Form a $512\times512$ mesh $D$ from $G$ by taking
\[
 D_{ij}=\max_{-8\le u,v\le8} G_{8i+u,\,8j+v},
\]
with integer offsets and periodic indices. Each $D_{ij}$ bounds $F$ within $1/512$ of $(i/512,j/512)$ in \emph{each lattice coordinate}. Indeed, rounding such a point to the nearest fine indices gives offsets in $[-8,8]$. The Euclidean rounding error is at most $\sqrt3/N<\delta$ since the two basis vectors have length $2$ and meet at $60^\circ$.

\head{Covering a sector by a single mesh entry}
By symmetry it suffices to average on $[0,\pi/6]$. For each row of the table, divide the radius range into intervals of length $1/d$ and use $n_\theta=\lceil0.524\,d\,r_{\max}\rceil$ equal angular bins, where $r_{\max}$ is the upper radius in the row. Let $r_0,t_0$ denote the midpoint radius and angle of a sector. Every point in that sector satisfies
\[
 |ru_\theta-r_0u_{t_0}|\le|r-r_0|+r_0|\theta-t_0|
 \le\frac1{2d}+\frac{\pi r_{\max}}{12n_\theta}<\frac1d.
\]
The approximation to $r_0u_{t_0}$ adds less than $10^{-6}$ in Euclidean norm (Section~\ref{arithmetic}). Round the two approximate lattice coordinates to the nearest mesh indices. For $G$, the total Euclidean error is at most
\[
 1/8000+10^{-6}+\sqrt3/4096<\delta.
\]
For $D$, each coordinate functional has norm $1/\sqrt3$ since the inverse map is $(x,y)\mapsto((x-y/\sqrt3)/2,y/\sqrt3)$. In each lattice coordinate the total error is at most
\[
 1/1024+(1/700+10^{-6})/\sqrt3<1/512.
\]
Thus the selected entry bounds $F$ on the whole sector in either case. Averaging the entries over angles and maximizing over the radial intervals gives the following bounds, rounded up to multiples of $10^{-7}$.
\begin{center}
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}lcrrr@{}}
\toprule
Radius range & Mesh & $d$ & $n_\theta$ & Upper bound for $\av$\\
\midrule
$[0,1.9]$     & $G$ & 8000 & 7965  & $0.0030949$\\
$[1.9,2.1]$   & $G$ & 8000 & 8804  & $0.0052079$\\
$[2.1,3.6]$   & $G$ & 8000 & 15092 & $0.0027064$\\
$[3.6,16]$    & $D$ & 700  & 5869  & $0.0030687$\\
$[16,64]$     & $D$ & 700  & 23476 & $0.0023511$\\
\bottomrule
\end{tabular}
\end{center}
Only the second row requires the larger bound in \eqref{targets}.

\newpage
\sect{tail}{A Fourier estimate for all larger radii}
Bilinearly interpolate $D$ on the torus. The value at each of the four corners bounds $F$ throughout its cell by Section~\ref{radii}, so the interpolant also bounds $F$. For $n=512$ write the normalized discrete Fourier transform of $D$ as
\[
 \widehat D_{ij}=\frac1{n^2}\sum_{a,b=0}^{n-1}
 D_{ab}\exp\!\left(-2\pi\mathrm{i}\frac{ia+jb}{n}\right).
\]
At integer frequency $(k,l)$ in lattice coordinates the interpolant has Fourier coefficient
\[
 \widehat D_{k\bmod n,\, l\bmod n}
 \sinc^2(k/n)\sinc^2(l/n),
 \qquad \sinc(t)=\frac{\sin(\pi t)}{\pi t},\quad \sinc(0)=1.
\]
Indeed the linear basis function $(1-n|x|)_+$ has Fourier transform $\sinc^2(k/n)/n$ at frequency $k$, by convolution of two intervals. Translating, periodizing and taking products gives the formula.

For any residue $i$, Parseval's identity applied to $e^{2\pi\mathrm{i}(i/n)x}$ on $[0,1]$ gives $\sum_{k\equiv i\bmod n}\sinc^2(k/n)=1$. Thus the product weights sum to one in each residue class, and the Fourier series converges absolutely. In class $(0,0)$ only the constant term survives.

\head{Averaging a Fourier mode over a circle}
The physical frequency $\xi$ pairs with the two basis vectors to give $k,l$. Both basis vectors have length $2$, so $|\xi|\ge\max(|k|,|l|)/2$. In any nonzero residue class $(i,j)$ this is at least $p/2$, where $p=\max(\min(i,n-i),\min(j,n-j))$ for $0\le i,j<n$.

The mean of $e^{2\pi\mathrm{i}\xi\cdot ru_\alpha}$ over $\alpha$ equals $J_0(2\pi r|\xi|)$ by rotating the coordinates and setting $t=\cos\alpha$ in the integral, where
\[
 J_0(x)=\frac1\pi\int_{-1}^1\frac{e^{\mathrm{i}xt}}{\sqrt{1-t^2}}\dd t.
\]
For $x>0$ deform the segment into the upper half-plane along the vertical rays from $\pm1$, using the branch positive on $(-1,1)$. The small endpoint arcs contribute $O(\sqrt{\varepsilon})$ at radius $\varepsilon$, and the top edge vanishes by exponential decay. On both rays $|1-t^2|\ge2\operatorname{Im}t$, so
\[
 |J_0(x)|\le\frac2\pi\int_0^\infty\frac{e^{-xy}}{\sqrt{2y}}\dd y
 =\sqrt{\frac2{\pi x}}.
\]
Consequently the absolute value of the mean is at most $1/(\pi\sqrt{r|\xi|})$.

\head{Summing the bounds}
Sum over the residue classes using their unit total weights. The bounds computed in Section~\ref{arithmetic} give, for $r\ge64$,
\[
 \av(r)\le \widehat D_{00}+\frac1{\sqrt r}\sum_{(i,j)\ne(0,0)}
 \frac{|\widehat D_{ij}|}{\pi\sqrt{p/2}}
 <0.001794+\frac{0.011026}{\sqrt r}<0.00320.
\]
Together with Section~\ref{radii}, this proves \eqref{targets} and completes the contradiction in Section~\ref{contradiction}.

\newpage
\sect{arithmetic}{Reproducing the integer bounds}
\small
\setlength{\parskip}{3.5pt}
With Python~3, NumPy and Numba installed, run the verifier from the source archive with assertions enabled.
\begin{verbatim}
python3 anc/thirteen.py
\end{verbatim}
The script takes no input files. It checks rational bounds for the constants, builds the two meshes, computes the Fourier bounds and verifies the five rows of Section~\ref{radii}. It checks both the reported values and the inequalities in \eqref{targets} before printing \texttt{PASS}. The numerical tests use only integer arithmetic, including the two loops compiled by Numba.

\head{Directions and radial midpoints}
All divisions below truncate toward zero unless a rounding direction is specified. With $B=10^{15}$ use
\[
 \lfloor B\pi\rfloor=3141592653589793,\qquad
 \lfloor B\sqrt3\rfloor=1732050807568877.
\]
The script checks the first constant by Machin's formula $\pi=16\arctan(1/5)-4\arctan(1/239)$ and alternating sums, and the second by squaring.

For integers $p,q$ with $q>0$ and $|p|\le q$, \texttt{trig} approximates the cosine and sine of $\pi p/q$ in units of $1/B$. It truncates $|p|\lfloor B\pi\rfloor/q$ to an integer $t$ and uses $v_0=B$, $v_j=\lfloor v_{j-1}t/(Bj)\rfloor$ for $1\le j\le38$. Sum the even and odd terms with alternating signs and restore the sign of the sine. Each division contributes less than $1/B$ to the current term in real units. Its total propagation through subsequent terms, including the term itself, is at most $e^\pi/B$. The error per coordinate is bounded by
\[
 38e^\pi/B+2/B+\pi^{39}/39!<2\cdot10^{-12},
\]
where the last two terms cover the angle error and the Taylor remainder.

For the $j$th angular bin in Section~\ref{radii}, starting at $j=0$, use $p=2j+1$ and $q=12n_\theta$. Apply the inverse coordinate map there, truncating $y/\sqrt3$ first in units of $1/B$ and then both coordinates in units of $10^{-9}$. Each coordinate error is below $2\cdot10^{-9}$. Even at radius $64$ the Euclidean error is below $4(64)(2\cdot10^{-9})<10^{-6}$. For each radial midpoint $(2i+1)/(2d)$ the final rounding to mesh indices uses exact integer ratios, with half-integers rounded up.

\head{Bounds within an angular bin}
Write $T=10^7$. At a folded bin endpoint, evaluate $Tq=T\sin^2\phi/(2\cos^2\phi)$ using \texttt{trig}. The error before truncation is less than one integer unit since $\cos\phi\ge\sqrt3/2$ and both partial derivatives of $y^2/(2x^2)$ have magnitude below $2$ near these values. Subtract one from the truncated lower endpoint and add two to the truncated upper endpoint. Clip the former below at zero and the latter above at $T/40$. These are $Tq^-$ and $Tw^+$ in \eqref{bin}.

\head{Rounding the inverted balls}
For the retained centers in Section~\ref{balls}, $|c|\ge0.0074$, giving
\[
 \norm{A_c}_1\le \frac{2\sqrt2(0.0074)}{0.0074^2-\delta^2}<385,
 \qquad s_c<21.
\]
Compute $|c|^2$ exactly. In the numerator of $A_c$, use $\sqrt3$ truncated to twelve decimal places. Truncating the resulting components in units of $1/T$ gives $\widetilde A_c$ with $\ell^1$ error below $2/T+385\cdot10^{-12}<4/T$. Round $s_c$ up in units of $1/T^2$.

The direction at a bin midpoint is truncated in units of $1/T$, giving error below $1.01/T$ per coordinate. The projection error in addition to the rounded radius is therefore at most
\[
 4/T+\norm{\widetilde A_c}_1(\eta+1.01/T)
 \le 4/T+\norm{\widetilde A_c}_1\,1302/T,\qquad \eta=\pi/M.
\]
\newpage
\textbf{Integrating the bin bounds.} For $m^+=a/10^6$, round the loss in \eqref{bin} down by using the integer
\[
 \min\!\left(Tq^-,\left\lfloor\frac{T(10^{12}-a^2)}{2a^2}\right\rfloor\right).
\]
Let $z$ be $Tw^+$ minus this integer. Sum $\max(12z,z)$ over the bins that remain, obtaining $S$. In units of $1/T$, store $1$ plus the truncation of
\[
 \frac{S}{12M\cdot10^6}
 \begin{cases}
 6283186 & S\ge0,\\
 6283185 & S<0.
 \end{cases}
\]
This is an upper bound because $6.283185<2\pi<6.283186$. The smallest and largest stored fine mesh entries in integer units are $-56857$ and $92634$.

\head{Fourier coefficients}
Each row and then each column undergoes a normalized radix-two transform in units of $1/B$, starting with the exact mesh values. At a stage of length $2l$, combine coefficients $u,v$ from the even and odd transforms as $(u\pm e^{-\pi\mathrm{i}j/l}v)/2$, $0\le j<l$. Use \texttt{trig} for the multiplier. Truncate real and imaginary parts after complex multiplication and again after division by two.

The exact intermediate values have modulus at most $0.01$ by averaging, since all input values do. The complex multiplier error is below $3\cdot10^{-12}$. If the previous maximum error is $E\le10^{-11}$, the new maximum error is at most
\[
 E+\tfrac12(0.01+E)\,3\cdot10^{-12}+4/B<E+10^{-13}.
\]
There are $18$ stages, so $10^{-11}$ is a valid error allowance per complex coefficient.

Write $(x,y)$ for the two stored integers of a coefficient. At frequency zero, $x+10000$ bounds $B\widehat D_{00}$ from above. For each nonzero residue class use $p$ from Section~\ref{tail} and compute
\[
 s=\left\lceil\sqrt{x^2+y^2}\right\rceil+10000,\qquad
 \left\lceil\sqrt{\frac{20000s^2}{314^2p}}\right\rceil.
\]
The second integer bounds $B|\widehat D_{ij}|/(\pi\sqrt{p/2})$ since $\pi>3.14$. The resulting bounds for the mean and the sum in Section~\ref{tail}, respectively, in units of $1/B$, are
\[
 1\,793\,877\,758\,869\qquad\text{and}\qquad11\,025\,541\,983\,232.
\]

\head{Integer ranges}
The Python script uses arbitrary-precision integers except for the arrays and the compiled loops. Mesh values fit in signed $32$ bits. The projection tests use signed $64$-bit integers. The absolute dot products are below $401T^2$ and the projection errors below $22T^2$. Each summand of $S$ has absolute value at most $3\cdot10^6$, so $|S|\cdot6283186<5\cdot10^{17}$. In the radial loops the index numerators are below $4096\cdot89600\cdot10^9+8000\cdot10^9$, and a row sum has absolute value below $23476\cdot10^5$.

\begingroup
\small
\pdfbookmark[1]{References}{refs}
\renewcommand{\refname}{\sffamily\large\color{ink}References}

\endgroup
\end{document}